\documentclass[11pt,a4paper]{article}
\usepackage[top=25mm,bottom=24mm,left=26mm,right=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,enumitem,xcolor,hyperref}
\definecolor{ink}{HTML}{152838}
\definecolor{sea}{HTML}{254594}
\definecolor{soft}{HTML}{EEF2FB}
\definecolor{halt}{HTML}{983A15}
\definecolor{muted}{HTML}{496171}
\hypersetup{colorlinks=true,linkcolor=sea,urlcolor=sea,citecolor=sea,pdfauthor={Sayed Barez (research coordination)}}
\setlist{leftmargin=1.7em,nosep,itemsep=4pt}
\newcommand{\heading}[2]{\newpage\phantomsection\pdfbookmark[1]{#2}{sec#1}{\sffamily\bfseries\color{sea}\large #1\hspace{.65em}}{\sffamily\bfseries\color{ink}\LARGE #2}\par\vspace{4pt}}
\newcommand{\lead}[1]{\par\smallskip{\color{sea}\sffamily\bfseries #1}\par\nobreak}
\newcommand{\byline}[1]{{\sffamily\bfseries\color{sea}\small #1}\par\vspace{4pt}}
\newcommand{\bigtitle}[1]{{\sffamily\bfseries\fontsize{26}{29}\selectfont\color{ink}#1\par}\vspace{6pt}}
\newcommand{\panel}[1]{\par\smallskip\begingroup\setlength{\fboxsep}{10pt}\colorbox{soft}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep\relax}\color{ink}#1\end{minipage}}\endgroup\par\smallskip}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}

\newcommand{\rk}{\operatorname{rank}}
\newcommand{\GL}{\operatorname{GL}}

\newcommand{\pow}[1]{^{\boxtimes #1}}
\begin{document}
\color{ink}
\setlength{\abovedisplayskip}{7pt}\setlength{\belowdisplayskip}{7pt}
\setlength{\abovedisplayshortskip}{3pt}\setlength{\belowdisplayshortskip}{4pt}

\hypersetup{pdftitle={Universality of Exact Tensor Catalysis}}
\newcommand{\N}{\mathbb N}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\boxp}{\boxtimes}
\newcommand{\go}{\longrightarrow}
\newcommand{\cgo}{\xrightarrow{\mathrm{cat}}}
\newcommand{\paperref}[1]{\hyperlink{r#1}{[#1]}}
\newcommand{\fin}{\hfill$\square$}
\newcommand{\mcol}{\mathcal D}
\newcommand{\lin}{\mathcal F}
\newcommand{\M}{\mathcal M}
\newcommand{\Id}{\mathrm{Id}}
\byline{TENSOR RESTRICTION AND COMPUTABILITY}
\bigtitle{Universality of exact tensor catalysis}
{\sffamily\large\color{muted}One entry and the halting problem\par}
{\sffamily\small Research coordination by Sayed Barez\par}
\lead{Abstract}
For every computably enumerable set \(E\subseteq\mathbb N\), we construct fixed strictly positive integer three-tensors \(U,B\) such that, for \(A_n=U+n e_{111}\), exact catalytic restriction from \(A_n\) to \(B\) exists exactly when \(n\in E\). The same condition governs restriction at some positive equal power and at every sufficiently large equal power. The catalyst can have arbitrary finite dimensions on all three parties and is returned exactly. All three equivalences hold over every field of characteristic zero. The explicit halting family has \((A_n)_{111}=373320+n\). Two direct-sum copies of every source power suffice for the corresponding target power, and every instance has asymptotic conversion rate one. We also characterize the parameter sets of the three tests over algebraically closed fields of characteristic zero and give an undecidable binary family over every nonzero commutative ring with identity.

\panel{\textbf{Main result.} Fix any computably enumerable set $E\subseteq\N$. There are strictly positive integer three-tensors $U,B$ of fixed, possibly different formats, and one coordinate tensor $e_{111}$, such that for $A_n=U+n e_{111}$, over every field of characteristic zero,
\[
\begin{aligned}
 n\in E
 &\iff A_n\boxp C\go B\boxp C
             \text{ for a nonzero finite three-tensor }C\\
 &\iff A_n\pow N\go B\pow N\text{ for some }N\ge1\\
 &\iff A_n\pow N\go B\pow N\text{ for all sufficiently large }N .
\end{aligned}
\]
An arrow denotes one linear map per party. The catalyst may involve all three parties, with no prescribed format. It must be returned exactly.}

Taking $E$ to be the halting set gives a single fixed target. The source entry at $(1,1,1)$ encodes the machine, and exact conversion is possible precisely when the machine halts. Section 18 gives the encoding.

\heading{1}{Exact restriction and main results}
A three-tensor over a field is an element of $V_1\otimes V_2\otimes V_3$ in finite dimensions. We use the direction $A\go B$ when $B=(L_1\otimes L_2\otimes L_3)A$ for three linear maps. The product $\boxp$ groups corresponding parties, and $\oplus$ uses disjoint coordinate blocks on each party. Write $J_d$ for the tensor of format $(1,d,d)$ with sole matrix slice $I_d$.

A \emph{catalyst} for this transformation is any nonzero finite three-tensor $C$ with $A\boxp C\go B\boxp C$. We write $A\cgo B$. The output is the product with the very same $C$. Over $\C$, for nonzero pure states the arrow is equivalent, up to normalization, to conversion by stochastic local operations and classical communication with nonzero success probability. Each local matrix can be scaled to a contraction. Conversely a nonzero successful product branch supplies the maps. We impose no positive lower bound on that probability.

For $N\ge1$ define the integer
\[
 m_N(A,B)=\min\{r\ge1:\ (A\pow N)^{\oplus r}\go B\pow N\}.
\]
Write $r_1(A)$ for the rank of the first flattening. It is the dimension of the span of the slices obtained by contracting the first leg. We write $A^{\boxtimes 0}$ for the one-dimensional unit tensor.

\lead{Theorem A \enspace A fixed target and one variable entry}
The main result on page 1 holds with the following additional properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $r_1(A_n)=r_1(B)>1$ and $m_N(A_n,B)\le2$ for every $n,N$.
\item For every $n$, a Laurent-polynomial family of local maps sends $A_n$ to $B+tD$ for a fixed tensor $D$. This is a degeneration after clearing poles.
\item The construction can forbid single-copy conversion for every $n$, including all $n\in E$. If the program used to recognize $E$ halts after visiting $L$ configurations, counting the initial and final ones, the least $d$ with $A_n\boxp J_d\go B\boxp J_d$ is exactly $\lceil L/2\rceil$. We arrange $L\ge3$.
\item The yes and no cases are unchanged by extending the ground field in characteristic zero. For integer inputs all yes witnesses needed for the equivalence can already be taken over $\Q$.
\end{enumerate}

The equal first ranks imply that even with $e^{o(N)}$ direct-sum copies, conversion from power $N$ to power $M$ requires $M\le N+o(N)$. Part (i) gives the matching rate. In fact $A_n\pow{N+1}\go B\pow N$ for every $N$. The spare copy supplies $J_2$ by a slice contraction, as made explicit in Section 10.

\lead{Proof structure}
Sections 3--5 handle arbitrary catalysts. Sections 6--11 encode a single computation and relate its length to catalyst size and copy count. Sections 12--13 establish parameter universality. The independent group-theoretic construction in Sections 14--16 reuses the same marker lemma. Sections 17 and 18 give the countdown and universal programs.

\heading{2}{Prior work and the new obstruction}
Chen, Chitambar, Duan, Ji and Winter \paperref{CCDJW} studied multiple-copy and catalyst-assisted stochastic transformations. Their Theorem 10 gives the implication from equal powers to catalysis. Their concluding questions ask for criteria for the two conversions. Our result rules out a total effective criterion for arbitrary rational input states over $\C$.

The October 2026 Astra N680 manuscript \paperref{N680} reports an undecidability construction when the catalyst is required to be $J_d$. It introduces a two-sided matrix encoding, rank-drop tests to control changes of slice coordinates, and a distinguished slice that separates marker coordinates from equation coordinates. Sections 3--5 extend the matrix argument to unrestricted three-party catalysts.

\lead{Arbitrary catalysts and slice mixing}
When the first leg of a catalyst is one-dimensional, an invertible change of the slice labels acts on the label space alone. A general catalyst has an entire matrix space $W$ of slices. The change of labels now acts on $K^m\otimes W$. Even if the image of every basis label has just one nonzero label, all the information could have moved into $W$ while the visible label stays fixed.

We force the information to return. One particular label has the same matrix rank on both sides and the smallest possible cost. As long as it is the only output label, feed it back in on a fresh copy. Invertibility prevents permanent confinement. At the first exit, tests on each pair of labels force a common auxiliary matrix and identify the original labels. This is the argument of Sections 3--5.

\lead{Equal powers and asymptotic rate}
First, an arbitrary catalyst and an equal-power conversion are different kinds of witnesses. We build the required auxiliary identity into a power using two internal coordinates. This also preserves dependence on a single source entry. Second, the reduction should survive even when asymptotic comparison is easy. We obtain a conversion that loses just one auxiliary coordinate at a time, whether or not the computation halts.

\lead{Relation to asymptotic tensor geometry}
The distinction here occurs at the exact endpoint. OpenAI's arithmetic tensor geometry \paperref{O} studies conversion with arithmetic and Euclidean errors. Barez \paperref{B} studies semistability and slice-rank limits. All instances here satisfy the ordinary asymptotic comparison, so every monotone, additive, multiplicative normalized spectral point orders the pair in the same direction. That fact alone cannot decide exact catalysis.

\heading{3}{A pencil whose labels can be recovered}
Work first over a field $K$. Represent a tensor by its matrix pencil $A(x)=\sum_{i=1}^m x_i A_i$. A map on the second and third parties acts by left and right multiplication, with the transpose of the third map absorbed into the right multiplier.

Take equally long lists of square matrices $M_i,N_i$, each of fixed side length at most $s$ within its own list. The first matrix in each list is the anchor. Require
\[
                     \rk M_1=\rk N_1,\qquad m\ge3 .
\]
Use three consecutive copies of each matched pair of slices, anchor first. The label count $m$ and indices $1,\ldots,m$ refer to the repeated list. Choose integers $D>s$ and $H>4mD$. Add the same diagonal matrix to both pencils by block sum,
\[
 \mcol(x)=\bigoplus_{i=1}^m x_i I_{H+iD}
           \ \oplus\!
           \bigoplus_{1\le i<j\le m}(x_i+x_j)I_H,\quad
 A(x)=M(x)\oplus\mcol(x),\quad B(x)=N(x)\oplus\mcol(x).
 \tag{1}
\]
In this display and below $x_i$ are coordinates on the slice-label space. The diagonal blocks are called markers. The common first flattening rank is $m$ by the singleton blocks. Put $R_0=\rk A_1=\rk B_1=mH+D+\rk M_1$.

\panel{\textbf{Lemma 3.1 \enspace Arbitrary catalysts reduce to a matrix identity.}
If $A\cgo B$, then for some $d\ge1$ and rectangular matrices $P,Q$ over $K$,
\[
                 P(M_i\otimes I_d)Q=N_i\otimes I_d
                          \quad(1\le i\le m).                    \tag{2}
\]
Conversely (2) gives $A\boxp J_d\go B\boxp J_d$. If the given catalyst is $J_f$, one can take $d=f$ in (2).}

\lead{The slice-space map}
Let $W$ be the nonzero matrix slice space obtained from a catalyst $C$ by contraction on its first leg. For $z=(z_1,\ldots,z_m)\in W^m$ write $A[z]=\sum_i A_i\otimes z_i$, and similarly for $B$. These parametrizations are injective by the markers. In a catalytic restriction write $L,R$ for the maps on the two matrix indices. The span of $L A[z]R$ contains the target slice space, because the first map acts by precomposition on covectors. The original source and target slice spaces both have dimension $m\dim W$. Thus this forward map is an isomorphism onto the target slice space. Composing it with the source parametrization and the inverse target parametrization gives a linear automorphism $G$ of $W^m$ such that
\[
                        L\,A[z]\,R=B[Gz]\qquad(z\in W^m).
                                                                    \tag{3}
\]
In particular $\rk B[Gz]\le\rk A[z]$. There is no assumption that $G$ acts separately on its two factors.

\heading{4}{The first exit from a single label}
Choose $w\in W$ of least nonzero matrix rank $\rho$. Let $V=K^m\otimes w$ and $F=e_1\otimes W$. There is a least $l\ge1$ with $G^lV\not\subseteq F$. Otherwise the span of all $G^jV$ for $j\ge1$ would be a $G$-invariant subspace of $F$. Since $G$ is invertible in finite dimension, this span is invariant under $G^{-1}$ as well. It would contain $V$, a contradiction. For a quantitative bound let $V_j=\sum_{a=0}^j G^a V$. For $1\le j<l$ we have $GV_{j-1}\subseteq F$, so $\dim V_j\ge m+\dim V_{j-1}-1$ since $\dim(V\cap F)=1$. As $V_{l-1}\subseteq V+F$, this gives $l-1\le(\dim W-1)/(m-1)$.

For $z\in F$ the two pencils have the same rank, since the first slices have equal rank. Thus repeated use of (3), \emph{only while the preceding output is in $F$}, gives
\[
                 \rk B[G^l(x\otimes w)]\le \rho\,\rk A(x)
                              \quad(x\in K^m).                    \tag{4}
\]
For $l=1$ this is just (3).

\lead{Step 1 \enspace Basis directions stay single}
Suppose a tuple $z$ has $u$ nonzero components. The singleton blocks and the pairs with exactly one nonzero component contribute at least
\[
       \rho\left(u(m+1-u)H+D\sum_{j:z_j\ne0}j\right)
                                                                    \tag{5}
\]
to $\rk B[z]$. For $x=e_i$, the upper bound in (4) is at most $\rho(mH+iD+s)$. For $2\le u<m$ we have $u(m+1-u)\ge2m-2>m$. For $u=m$, the additional term $Dm(m+1)/2$ exceeds $mD+s$, including in characteristic two. Hence
\[
                  G^l(e_i\otimes w)=e_{j(i)}\otimes w_i,\qquad
                      j(i)\le i,\qquad w_i\ne0 .
\]
In particular $j(1)=1$, and equality of the first slice ranks gives $\rk w_1=\rho$.

\lead{Step 2 \enspace Two-label tests force the same matrix}
For $i\ne j$ use $x=e_i-e_j$. The pair joining these indices vanishes, so the upper bound in (4) is at most
$\rho((2m-2)H+(i+j)D+s)$. If the two output labels differ and $w_i\ne w_j$, then the corresponding output pair contributes an additional nonzero block. The output rank is at least $\rho(2m-1)H$, a contradiction.

There are at least two different output labels by the definition of exit and $j(1)=1$. Comparing each vector with one having a different label shows that all $w_i$ equal a common $w'$. The automorphism is injective, so the $j(i)$ are distinct. A permutation with $j(i)\le i$ is the identity. We have proved
\[
                          G^l(x\otimes w)=x\otimes w',
                     \qquad \rk w'=\rk w=\rho .                   \tag{6}
\]

\heading{5}{Turning the exit into a restriction}
Rank inequalities alone would not produce (2). We now follow the actual matrices implementing (3).

Start with $A(x)\otimes w$. Apply $L,R$ to get $B[G(x\otimes w)]$. If $l>1$, this is $B_1\otimes w^{(1)}(x)$, with $w^{(1)}(x)\in W$. Keep $B_1$ untouched and apply the same two matrices to $A_1\otimes w^{(1)}(x)$ using a fresh copy of the anchor. Continue through the first exit. The resulting two fixed linear maps, including the required reorderings of matrix indices, send
\[
 A(x)\otimes A_1^{\otimes(l-1)}\otimes w
       \quad\longmapsto\quad
 B(x)\otimes B_1^{\otimes(l-1)}\otimes w'                       \tag{7}
\]
for every $x$. The dependence on $x$ has not been used to choose any map. At the last step use (6). The two auxiliary matrices in (7) both have rank
\[
                            d=\rho R_0^{\,l-1}.
\]
By row and column operations, a matrix of rank $d$ both supplies and can be obtained from $I_d$ by rectangular multiplication. Thus we have a simultaneous sandwich of all marked slices at dimension $d$. When $C=J_f$, $W$ is one-dimensional and the first step already exits. In this case $d=f$.

\lead{Separation of markers and core equations}
Choose $x_*$ in the subspace on which each consecutive triple of coordinates sums to zero. Both bare pencils vanish there. No form $x_i$ or $x_i+x_j$ vanishes identically on this subspace, because every nonzero vector in the span of the triple-sum forms involves at least three coordinates. Over an infinite extension we may therefore choose $x_*$ with $\mcol(x_*)$ invertible.

In core and marker blocks, the resulting equation at $x_*$ has the form
\[
 \begin{pmatrix}P_{11}&P_{12}\\P_{21}&P_{22}\end{pmatrix}
 \begin{pmatrix}0&0\\0&D_*\end{pmatrix}
 \begin{pmatrix}Q_{11}&Q_{12}\\Q_{21}&Q_{22}\end{pmatrix}
 =\begin{pmatrix}0&0\\0&D_*\end{pmatrix},
 \qquad D_*=\mcol(x_*)\otimes I_d .
\]
The lower-right blocks $P_{22},Q_{22}$ are square and invertible. The off-diagonal equations force $P_{12}=Q_{21}=0$. These equalities concern matrices already defined over $K$ and descend immediately. Reading the core block on every slice gives (2). The converse extends $P,Q$ by identities on the marker blocks. This proves Lemma 3.1. \fin

\textbf{Quantitative point.} If the local dimensions of $C$ are at most $b$, the recovered size is at most $bR_0^{\lfloor(b-1)/(m-1)\rfloor}$. The estimate uses $\rho\le b$ and $\dim W\le b$. It makes no assumptions on the entries of $C$.

\lead{Delayed exit under a cyclic permutation}
Take $A=B$ and let the catalyst be another copy of $A$, with the anchor of minimum slice rank. Swap the two whole copies on each party. On labels this sends $x\otimes e_1$ to $e_1\otimes x$. The entire visible input has disappeared into the catalyst. The next application returns it. Cyclically rotating more copies gives arbitrarily long delays. This explains why the argument cannot stop after just the first rank test.

\heading{6}{Quadratic equations as tensor slices}
Write $E_{ij}$ for matrix units with indices $0,\ldots,t$, and let $X_1,\ldots,X_t$ denote unknown square matrices of the same positive dimension. Consider finitely many noncommutative equations
\[
    F(X)=aI+\sum_i b_iX_i+\sum_{i,j}c_{ij}X_iX_j=0 .
\]
Higher products or polynomial expressions are reduced to quadratic equations by naming intermediate results. Over any ring an assignment to the old variables extends by actual evaluation of these expressions. All constants in the equations are integer multiples of the identity unless parameters are specified.

\lead{The scalar target}
Use one anchor, a tie for each unknown, and a slice for each equation. The paired bare slices on the source and target are
\[
 \begin{array}{lll}
 \text{anchor} & E_{00} & 1\\
 \text{tie for }i & E_{i0}+E_{0i} &0\\
 \text{equation }F & aE_{00}+\sum b_i E_{i0}-\sum c_{ij}E_{ij}&0 .
 \end{array}                                                       \tag{8}
\]
The contribution of $E_{0i}$ can equivalently encode $-X_i$. A fixed scalar right side can be put directly in the target. Repeat the paired list three times per entry as in Section 3.

For a sandwich (2) decompose $P$ into block columns $P_i$ and $Q$ into block rows $Q_i$ of order $d$. The anchor gives $P_0Q_0=I_d$. Over a field both are invertible. Replace $P,Q$ by $P_0^{-1}P,QP_0$, which preserves scalar right sides and gives $P_0=Q_0=I_d$. Then $P_i=-Q_i=X_i$ by the ties. Substitution gives $F(X)$ exactly, in the stated multiplication order. Conversely these choices give a sandwich from any solution. This forward construction works integrally.

\lead{Degeneration and rank-one defects}
First, replace each desired fixed equation $F_j(X)=0$ by
\[
                F_j(X)-Z_0 W_j=0,\qquad Z_0=0,                  \tag{9}
\]
with common $Z_0$ and separate $W_j$. Leave normalization, ties and any input loads exact. Solvability is unchanged. With $Z_0=tI$ and $W_j=t^{-1}F_j(X)$ only the $Z_0=0$ slice fails, by $tI$, repeated three times. Denominators can be cleared by powers of $t$. This explains the claimed degeneration.

Second, suppose an assignment in size $d$ fails only by matrices killing a common subspace of dimension $d-1$. Take its inclusion $J$ and a left inverse $L$. Multiplying the proposed sandwich on the two output sides by $L,J$ gives exact target slices of size $d-1$. Do the same on every scalar marker coordinate. Thus for the ordinary marked pair $A^\circ,B^\circ$,
\[
                  A^\circ\boxp J_d\go B^\circ\boxp J_{d-1}.    \tag{10}
\]
Only the final residuals must vanish there. Invariance of this subspace under the unknowns is unnecessary.

\heading{7}{A finite-dimensional clock}
A finite register program has finitely many states, an initial state $o$ without incoming edges, and a halting state $h\ne o$. Registers start at zero. An instruction applies a polynomial update or branches on a register being zero. Parameters can be read as constant registers. A finite list of extra states puts every program in this form. We count configurations, including the initial one and, on a halting run, the terminal one.

\panel{\textbf{Lemma 7.1.} Over a characteristic-zero field the program admits a finite system of matrix equations with a positive-dimensional solution precisely when it halts. If the halting length is $L$, the smallest solution dimension is $L$. For each $d<L$, or every $d$ on an infinite run, the system has a size-$d$ assignment with only one rank-one error.}

\lead{Equations}
Take pairwise orthogonal algebraic idempotents $P_q$ with sum $I$ for the states. Here orthogonality means $P_qP_{q'}=0$ for distinct labels. Require register matrices $X_j$ to commute with one another and with the $P_q$, with $X_jP_o=0$. The parameters are scalar matrices. Introduce forward and backward matrices $S,T$ and a clock $H_0$. Require
\[
  TS=I-P_h,\quad ST=I-P_o,\quad SP_h=0,\quad
                    H_0 S-S H_0=S.                               \tag{11}
\]
For an unconditional state let its outgoing projector be $Q=P_q$. At a zero test on $X_j$ split $P_q=Q_0+Q_1$ into orthogonal idempotents supported on $P_q$, commuting with the registers. Require
\[
                   X_jQ_0=0,\qquad D_q X_j Q_1=Q_1               \tag{12}
\]
with a new unknown $D_q$. Equivalently one can require $D_q X_j=Q_1$, replacing $D_q$ by $D_qQ_1$ in the forward direction. For each outgoing edge with projector $Q$, next state $q'$ and register update $(f_j)_j$, require
\[
               P_{q'}SQ=SQ,\qquad X_jSQ=S f_j(X)Q .             \tag{13}
\]
A pure test has identity update. These are finite polynomial equations. Quadraticization uses extra variables for intermediate operations and keeps each final equality as a separate test.

\lead{Nilpotence of the shift}
In any finite-dimensional solution $S$ is nilpotent. Indeed $H_0 S^j=S^j(H_0+jI)$, so the stable image of $S^j$ for large $j$ is $H_0$-invariant. There $S$ is invertible. Multiplying the commutator identity by $S^{-1}$ and taking traces would give the dimension of that image equal to zero in the field. Characteristic zero forces zero dimension. Now $ST=I-P_o$ implies $P_o\ne0$.

\heading{8}{From the clock to a computation}
Pick $0\ne v\in\im P_o$. It is a common register eigenvector with eigenvalues zero. At a test, a common eigenvector in the current state belongs to the correct outgoing summand. A nonzero tested value rules out its $Q_0$ part by (12), and value zero rules out its $Q_1$ part. This uses commutation with the tested register. No simultaneous diagonalization of arbitrary solutions is assumed.

Equation (13) now propagates the state and the register eigenvalues exactly. At each nonhalting step $TS=I$ on the current state, so the next vector is nonzero. Nilpotence forces a halt. If $S^{L-1}v$ is the first halting vector, then $S^L v=0$. The $L$ vectors $v,Sv,\ldots,S^{L-1}v$ are linearly independent by applying powers of $S$ to a putative relation.

Conversely put one basis vector at each configuration of a halting run. Use the forward shift and the backward shift with zeros at the endpoints. The clock is diagonal with entries $0,\ldots,L-1$. The registers, state projectors and branch projectors are diagonal along the run. On each nonzero test take the reciprocal there and zero elsewhere for $D_q$. This realizes dimension $L$.

Stopping instead after $d$ nonterminal configurations gives the same construction with $S$ zero on the last one. Only $TS=I-P_h$ fails, by the negative last-coordinate projector. The equations on outgoing edges still hold there because their two sides contain the forward shift applied to a scalar multiple of that basis vector. \fin

\lead{Padding the dimension without changing the answer}
Replace the unit of the program system by an idempotent $e$, impose $X=eXe$ for the original internal variables, and add unrestricted auxiliary variables $u,v$ with
\[
                         e^2=e,\qquad e+u e v=I .               \tag{14}
\]
The parameter loads $C_j=\lambda_j I$ stay outside the corner. In it, use $eC_je$ as the parameter. For a solution in dimension $d$, restriction to $\im e$ solves the old system there, and $\rk(I-e)\le\rk e$. Thus the old dimension is positive. Conversely, an old solution of dimension $l$ embeds into every dimension $l\le d\le2l$ by factoring the identity of the complement through $\im e$. Direct sums of the length-$L$ solution and these intervals realize every $d\ge L$.

Apply (9) after quadraticizing the fixed equations, leaving the scalar loads hard. On a truncated history take $e=I$, $u=v=0$ and all slack variables zero. Consequently the padded equations have a solution in size $d$ exactly for $d\ge L$, with $L=\infty$ on nonhalting inputs. They also give (10) for every $d\ge2$, even on nonhalting inputs. In an exact dimension we may simply discard one coordinate.

\heading{9}{One changing coordinate}
A direct doubling of a pencil would repeat the input entry. Instead use a two-dimensional internal space with
\[
            P=\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad
            F=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
Start with a system as above including a distinguished unknown $X_c$ and a scalar load $X_c=\lambda I$. All fixed equations, after (9), have integer coefficients. The following construction handles several loads by adjoining independent triples of extra labels, so we describe one.

Enlarge the list of variables by $Z,Y,W$. Tensor the anchor, ties for all labels and all fixed slices in (8) with $I_2$, likewise the target. Instead of the scalar load add four source slices, with zero targets,
\begin{align*}
 &E_{Z0}\otimes I_2-\lambda E_{00}\otimes P,\qquad
 E_{Y0}\otimes I_2-E_{00}\otimes F,\\
 &(E_{W0}+E_{YZ})\otimes I_2,\qquad
 (E_{c0}-E_{Z0}+E_{WY})\otimes I_2 .
\end{align*}
Repeat every matched equation three times. Use (1) with all marker sizes doubled, taking $D=s+1,\ H=5mD$ where $s$ counts the source labels including the anchor before doubling. Lemma 3.1 applies with $2D,2H$ and core bound $2s$. Denote the marked pair by $A(\lambda),B$.

\lead{Soundness with unrestricted mixing}
If there is any catalyst, (2) holds for some $d$. The anchor now has a square block of size $2d$. Its normalization by conjugation still works because each right side is scalar on the whole $2d$-space. In the normalized variables the four gates say
\[
 Z=\lambda P\otimes I_d,\quad Y=F\otimes I_d,\quad W=YZ,\quad
 X_c=Z+WY=\lambda I_{2d}.
\]
Thus the original equations have a solution in dimension $2d$. We did not assume any tensor-product form for the unknown block matrices. Conversely a solution in dimension $2d$ extends by the displayed assignments and gives a restriction with $J_d$. For a given pair catalyst $J_d$, Lemma 3.1 uses exactly that $d$. We conclude
\[
        A(\lambda)\boxp J_d\go B\boxp J_d
                   \quad\Longleftrightarrow\quad 2d\ge L(\lambda).
                                                                    \tag{15}
\]
Here $L(\lambda)$ is the run length, set to infinity on nonhalting inputs. In particular arbitrary three-party catalysis is possible for this pair if and only if the program halts.

\textbf{The remaining issue.} Equation (15) alone supplies no method of obtaining an amplifier from equal powers of the original source. The next step provides that method.

\heading{10}{Powers with a shared auxiliary pair}
Define an ordinary marked pair $A^\circ(\lambda),B^\circ$ on the same first labels. Use one copy of the markers and the undoubled old core. In the core, the three extra ties and the first three extra gates are zero. The last gate becomes $E_{c0}-\lambda E_{00}$ and the extra variable coordinates are omitted. In particular $B=B^\circ\boxp J_2$.

\lead{Exposing the pair}
There is a single-copy restriction
\[
                   A(\lambda)\go A^\circ(\lambda)\boxp J_2 .
\]
Keep the markers and old coordinates. Send the three new row blocks into the anchor row block by $U_Z=\lambda P,\ U_Y=F,\ U_W=F\lambda P$, and use block rows $-U_i$ in the right multiplier into the anchor column. Thus the added ties vanish in the core and the first three extra gates give zero. The last gate contributes $E_{c0}\otimes I_2-E_{00}\otimes(U_Z+U_W U_Y)$, exactly as required. These two linear maps depend on the parameter but are fixed across all input labels.

\lead{An exact conversion whenever the machine halts}
On $N$ copies preprocessing supplies $(A^\circ)^{\boxtimes N}\boxp J_{2^N}$. If $2^N\ge L$, the ordinary equations have a solution in that dimension. Use the resulting restriction on the first ordinary tensor and the whole auxiliary pair. It returns the same pair exactly. Repeat on the other $N-1$ factors to obtain $B\pow N$. This proves eventual success.

Conversely if $A\pow N\go B\pow N$, put
\[
                    C=\bigoplus_{j=0}^{N-1} A\pow j
                                       \boxp B\pow{N-1-j}.
\]
The two products $A\boxp C$ and $B\boxp C$ have all middle summands in common. Use the given restriction on the remaining summand. This is the telescoping argument of \paperref{CCDJW}. Lemma 3.1 then forces a halt.

\lead{Two copies always suffice}
Two direct-sum copies of the preprocessed power supply $(A^\circ)^{\boxtimes N}\boxp J_{2^{N+1}}$. Add the two first-leg block spaces and keep the two other block labels as a common pair index. Apply (10) successively, decreasing the pair size by one each time. The remaining size is $2^{N+1}-N\ge2^N$. Restrict to $J_{2^N}$ and regroup. This proves $m_N\le2$ even on an infinite run.

A spare copy of $A$ supplies $J_2$ by contracting the anchor and restricting to two marker positions. It can therefore replace the extra direct-sum label in this argument. All the transformations respect simultaneous linearity on the untouched legs. With (9), preprocessing also gives a degeneration to $B$ with leading error $t$ on just the repeated slack slice of the ordinary core, tensored with $I_2$.

\heading{11}{Reading the time from a power}
There is a quantitative converse to the recycling construction. Let $R_0$ now denote the full rank of the first anchor slice of the marked two-dimensional construction. It depends on the program, not on the input.

\panel{\textbf{Proposition 11.1.} For every successful power,
\[
          A(\lambda)\pow N\go B\pow N\quad\Longrightarrow\quad
                         L(\lambda)\le 2R_0^{N-1}.
\]
Thus if the run halts after $L\ge3$ configurations, the least successful power $N_*$ satisfies
\[
     1+\left\lceil\log_{R_0}(L/2)\right\rceil
        \le N_* \le \lceil\log_2 L\rceil .
\]}

\textbf{Proof.} The minimum nonzero matrix rank in the output slice space of $B\pow N$ is $R_0^N$. Induct by viewing one label position as the outer pencil and the remaining positions as a matrix space. For one active component the first label is uniquely cheapest, by the singleton weights, and all other cases have strictly larger rank by (5). The lower value is attained on the all-first word. The same argument shows its uniqueness up to scalar.

The first flattening ranks on both sides of an equal-power restriction are $m^N$, so there is again an invertible forward linear map on slices. Fix the parameter and work in the original marked coordinates. Vary the slice label at one source position, setting the other $N-1$ labels to 1. For a basis input $e_i$ the rank ceiling is $\rk(A_i)R_0^{N-1}$. Applying (5) at each output position with minimum auxiliary rank $R_0^{N-1}$ shows that only one label occurs at each position. The image is a nonzero scalar times a single word, every letter at most $i$. The all-first word goes to itself up to scalar.

For $e_i-e_j$ choose any output position on which the corresponding words differ. The same two-label comparison as in Section 4 forces equality of the two complementary matrices including their scalars. The output word slices on the other positions are independent by injectivity of the pencil. Thus the words differ in exactly that one position and the scalars are equal. The claim for $N=1$ uses the one-dimensional empty product.

All words other than the all-first one must differ from it at the same position, since any two of them differ in just one position. There the labels are a permutation bounded above by their original indices, hence fixed. We recover (7) with auxiliary rank $R_0^{N-1}$, up to an irrelevant nonzero common scalar. Marker separation and Section 9 give a program solution of dimension $2R_0^{N-1}$. Section 10 gives the upper bound. \fin

\lead{What the size estimate rules out}
Together the two bounds say that for one fixed program, the first successful power, when it exists, has order $\log L$ with program-dependent constants. For a universal program, no computable function of the input length bounds those finite values. Otherwise the test in Section 12 at finitely many powers would decide halting.

\heading{12}{Parameter universality}
A $\Q$-constructible set in $K^a$ is a finite Boolean combination of integer polynomial zero sets. A computably enumerable union means that a program lists finite descriptions of the clauses, without any requirement that nonmembership be detected.

\panel{\textbf{Theorem B \enspace Parameter universality.} Over algebraically closed fields of characteristic zero, the following three tests on polynomial families of three-tensors with rational coefficients each realize exactly the computably enumerable unions of $\Q$-constructible sets.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Existence of an arbitrary finite catalyst.
\item Conversion at some positive equal power.
\item Conversion at every sufficiently large equal power.
\end{enumerate}
Every set in this class has a single realization common to all three tests, with a fixed target. Each parameter varies just one source entry, and all those entries lie on one coordinate line. The realization obeys $m_N\le2$ for all $N$.}

\lead{Upper bound on expressibility}
For each fixed triple of catalyst dimensions, existence of the catalyst and three local maps is an existential polynomial condition. Nonvanishing is a finite disjunction of coordinate inequations. The same holds for each fixed power. Effective elimination over algebraically closed fields \paperref{QE} gives constructible sets uniformly, and the possible formats or powers can be listed. For eventual conversion observe that successful exponents are closed under addition. Eventual success is equivalent to success at some two consecutive positive powers. Indeed every sufficiently large integer is a nonnegative combination of $N$ and $N+1$. This gives another enumerable union of constructible sets.

\lead{Realizing every such union}
Use a deterministic register program to run the enumerator, testing the output clauses successively. Ordinary counters are implemented with $0,1$, addition, subtraction and zero tests in characteristic zero. For explicit universality one can store the two parts of a Turing tape as integers in a fixed base with nonzero symbol digits. Push uses multiplication and addition. Pop uses repeated subtraction by unit steps with the residue tracked in the finite control, thereby computing quotient and remainder. An empty stack is detected by the zero test.

A clause can be presented in disjunctive normal form. Its polynomials are lists of signed integer multiples of monomials. The counter simulation reads the list, while a fixed finite number of field registers evaluate a monomial and accumulate a polynomial. Equality and inequation use the two branches of a zero test. Halt upon the first satisfied clause. This works for all inputs including transcendental parameters. The construction in Sections 6--10 realizes exactly this halting set. For several parameters use one triple $Z,Y,W$ per load. The argument about entries is given next.

\heading{13}{Positive integers and a single entry}
Each load in Section 9 has a parameter coefficient of the form
\[
             - (e_i+e_{i+1}+e_{i+2})\otimes f_0\otimes g_0 .
\]
The first indices are the triple for the gate loading $Z$ and differ between loads. The row and column indices are the first coordinates of the anchor block. Thus every direction is primitive, and the first factors have disjoint supports.

On the first dual space replace the three coordinate rows of each such triple by $-e_i^*,e_{i+1}^*-e_i^*,e_{i+2}^*-e_i^*$. The sign in the first row turns the slope positive. Leave all other rows unchanged. Each parameter now appears once with coefficient one. Reorder the rows if necessary.

\lead{Making every constant coefficient positive}
There is an unchanged triple of dual basis vectors $v_1,v_2,v_3$ on which the constant tensor equals one and all slopes vanish separately in every factor. Use the first anchor row on the first party and a matching diagonal position of the singleton marker $x_1$ on the two other parties. For each party add $K v_j$ to every dual basis vector except $v_j$ itself. This is a unimodular shear and leaves the slopes unchanged.

A new constant entry involving $a$ changed rows is a polynomial in $K$ of degree $a\le3$ with leading coefficient one. All entries are therefore positive for one sufficiently large integer. For example, if $M$ bounds the absolute constant entries after the preliminary row changes, take $K=8(M+1)$. The lower terms have total absolute value at most $M((K+1)^a-K^a)<K^a$ for $a>0$. Apply the same positivity argument separately to the target. All changes are independent of the parameter. This finishes Theorem B.

\lead{Theorem A and its computability consequences}
For a computably enumerable $E\subseteq\N=\{0,1,\dots\}$ take the enumerable union of singleton sets $\{\lambda=j\}$ for $j\in E$. On any characteristic-zero field a program can instead first search for the integer input by incrementing a counter and comparing it with the parameter. It then runs the recognizer for $E$. Add two initial steps if necessary. All constructions above work over that field, and on integer inputs all arithmetic for a finite path can be rational. This proves Theorem A.

Choosing the halting set gives a many-one complete computably enumerable set along a single positive integer line. On arbitrary rational tensors over $\C$ the three predicates are computably enumerable by Section 12, hence complete as well. The impossibility of a computable bound on witness sizes follows by deciding the finitely many bounded polynomial tests over $\C$. This applies separately to first successful powers and maximum local dimensions of a sufficient arbitrary catalyst. It also rules out any computable bound on the start of eventual success on the stated promise.

\lead{A single family for a complete set}
To fix the tensors once and for all, choose $E$ to be the set of encodings of machine and input pairs for which the machine halts. The fixed recognizer decodes the integer and runs the indicated simulation. Its number of instructions is fixed even though its execution time is not. The theorem is effective in a description of the recognizer.

\heading{14}{Binary inputs over every field}
We next remove dependence on characteristic, at the price of growing formats. A binary tensor here has only entries 0 and 1. The local maps need not be binary.

\panel{\textbf{Theorem C.} There is an effective family of pairs $A,B$ of binary three-tensors for which the following alternative is undecidable. The alternative is the same over every nonzero commutative ring with identity, using free modules of finite rank.
\begin{itemize}
 \item A finite catalyst exists and $m_N(A,B)=1$ for all sufficiently large $N$.
 \item No finite catalyst exists and $m_N(A,B)=2$ for every $N\ge1$.
\end{itemize}
All instances admit a formal degeneration and have exact asymptotic conversion rate one.}

\lead{Source of undecidability}
Bridson and Wilton \paperref{BW}, Theorem 2.1, extract from Slobodskoi's work a fixed finitely presented group $\Gamma$ for which it is undecidable whether a given word $w$ survives in some finite quotient. Only this undecidability assertion is needed for Theorem C.

We use two elementary facts. First, a finitely generated subgroup of $\GL_d(K)$ over any field can separate any particular nonidentity element in a finite quotient. Form the ring generated by all matrix entries of generators and inverses and the reciprocal of a nonzero entry of the difference from identity. Reduce at any maximal ideal. The residue field is finite. Indeed a field finitely generated as a ring in positive characteristic is finite by Zariski's lemma. In characteristic zero it would be a number field by that lemma over $\Q$, and its ring generators would be integral over $\Z[1/b]$ for some nonzero integer $b$. Such a ring cannot contain $1/p$ for a prime $p$ not dividing $b$. This proves the assertion.

Second, if $M$ has rank $r$ over a field, then $I_d=\sum_{j=1}^l P_j M Q_j$ is solvable if and only if $lr\ge d$. Necessity is rank subadditivity. For sufficiency split the identity into $l$ coordinate projections of rank at most $r$, each factoring through $M$.

\lead{The equations}
Represent the generators and their inverses by matrices satisfying the relators. Add invertible $a,t$, put $u=tat^{-1}$, and impose
\begin{align}
  u^2&=a^3,\tag{16}\\
  \sum_{j=1}^{4} P_j(w-I)Q_j+
         \sum_{j=1}^{8} L_j(ua-au)R_j&=I .\tag{17}
\end{align}
Here $w$ denotes the matrix of the evaluated word. All matrices have the same positive size. The second sum in (17) will be forced to vanish on any exact solution over a field. It will nevertheless supply the full identity if we allow (16) to fail in one dimension.

\heading{15}{A rank-one defect in every characteristic}
In a finite group, $a$ and its conjugate $u$ have the same order $q$. Equality $u^2=a^3$ forces $\gcd(q,2)=\gcd(q,3)=1$. Hence $u$ is a power of $u^2=a^3$, and $ua=au$. By finite separation from Section 14 this also holds in every finite-dimensional matrix solution over any field. Thus (17) implies that $w\ne I$, which can in turn be detected in a finite quotient of $\Gamma$.

Conversely, if $w$ survives in a quotient of order $b$, use copies of the regular permutation representation and pad by a trivial representation to attain any dimension $d\ge b$. At least half the coordinates are in full copies, on which $w$ has no fixed points. The rank of a permutation minus identity is the number of letters minus the number of cycles over any field. Thus $\rk(w-I)\ge d/4$. Set $a=t=I$ and use the first sum of (17). The same factorization can be made over $\Z$, as detailed below.

\lead{The assignment available on every input}
Let $d\ge4$, and let $D\le d$ be the largest even integer not divisible by three. Then $D\ge4$ and $d-D\le3$. Write $D=2m$. Choose $1\le q<D$ with $3q\equiv1\bmod D$. On $\Z/D$ let $a$ be addition of $q$. Write letters as $(b,j)$ for $bm+j$, where $b=0,1$ and $0\le j<m$, and set
\[
                   u(0,j)=(1,j),\qquad u(1,j)=(0,j+1\bmod m).
\]
Both are $D$-cycles, so $t(a^l(0))=u^l(0)$ gives a conjugating permutation. Fix the other $d-D$ letters. The permutation $u^2$ increments within the two halves. The permutation $a^3$ increments on the full cycle. They agree except at the last letter of each half, where the two outputs are exchanged. Equation (16) has rank-one defect with two opposite columns.

There are $2\min(q,D-q)\ge D/2$ letters where $a$ changes the half, since $q$ equals $(D+1)/3$ or $(2D+1)/3$. On each such letter $ua$ and $au$ differ in the second coordinate by $b^\prime-b$ modulo $m$ when $a$ changes half $b$ to $b^\prime$. This is nonzero since $m\ge2$. Consequently $\rk(ua-au)\ge D/4\ge d/7$. Use the trivial group representation for $\Gamma$ and supply (17) from its second sum.

\lead{Integral factorizations}
For permutation matrices $P,Q$ consider the cycles of $PQ^{-1}$. In a cycle $j_0,\ldots,j_{l-1}$ retain the $l-1$ difference columns $e_{j_{h+1}}-e_{j_h}$ of $P-Q$, omitting the closing edge. The indicator rows of the suffixes $j_{h+1},\ldots,j_{l-1}$ are dual to these columns over $\Z$. Coordinate selections and these rows therefore factor any coordinate projection of the required rank through $P-Q$. This proves both uses of (17) integrally.

\lead{The common kernel}
Let $x,y$ be the exceptional columns. Replacing $e_x$ by $e_x+e_y$ and omitting $e_y$ gives an integral injection into the kernel of the error, split by deletion of coordinate $y$. This is a direct summand even over a ring with zero divisors. This split inclusion lets us lose just one dimension.

\heading{16}{A reduction that works over rings}
\lead{Arranging binary coefficients}
Name intermediate values for products, sums and differences in the group construction. Use $X_i$ to stand for the evaluation of $E_{i0}$ in (8), so $E_{0i}$ evaluates to $-X_i$ and $E_{ij}$ to $-X_iX_j$. In particular
\[
 \begin{array}{ll}
 Z=XY &: E_{Z0}+E_{XY},\\
 Z=X+Y &: E_{X0}+E_{Y0}+E_{0Z},\\
 Z=X-Y &: E_{X0}+E_{0Y}+E_{0Z}.
 \end{array}
\]
Each displayed slice has zero target. Use fresh output labels and make a separate copy by a linear tie if a position would be repeated. A unit variable is fixed by the slice $E_{i0}$ with scalar target 1. For each final equality $X=Y$ use the slice $E_{Y0}+E_{0X}+E_{Z_0 W_j}$ with separate $W_j$ and impose $Z_0=0$ once. This is (9) with the appropriate sign. Gate definitions and the unit stay exact. All entries are binary.

Call the tripled, marked pair $A^\circ,B^\circ$. Set $A=A^\circ\boxp J_2$ and $B=B^\circ\boxp J_2$. The slack assignment with $Z_0=tI$ gives a formal degeneration on every input. For the assignment of Section 15 take all slack variables zero and all intermediate values exact. Only the final comparison in (16) fails. The split inclusion of Section 15 kills its error on all three repeated slices. Thus (10) holds over $\Z$ for every $d\ge4$. The recycling argument of Section 10 starts at $2^{N+1}$ with two direct-sum copies, and its smallest input size is $2^{N+1}-N+1\ge4$. This proves the two-copy bound over every ring. When the word survives, all sufficiently large powers work by the exact integral solutions at $d=2^N$. The telescoping construction is also integral. The tensors involved have unit entries, so the displayed catalyst remains nonzero over every ring considered here.

\lead{Reduction to a residue field}
Suppose a catalytic restriction exists over a nonzero commutative ring $R$ with identity. Let $I$ be the nonzero finitely generated ideal of entries of the catalyst. Choose a maximal ideal $\mathfrak m$ containing its annihilator. Then $I_{\mathfrak m}\ne0$, since otherwise a product of elements outside $\mathfrak m$ would annihilate all generators. By Nakayama's lemma, $I/\mathfrak m I\ne0$. Choose a linear functional from this vector space to the residue field that detects at least one generator.

The catalytic equality is linear in the entries of the catalyst once the local maps are fixed. The multipliers lie in $R$ and each evaluated term lies in $I$. Project those terms first to $I/\mathfrak m I$, then apply the functional, reducing the maps modulo $\mathfrak m$. The resulting catalyst over the residue field is nonzero. Incorporate $J_2$ into it and apply Lemma 3.1 to the ordinary pair. This forces the word to survive. An equal-power conversion also reduces to the residue field. The equal first ranks there give the rate upper bound over $R$. This completes Theorem C. \fin

\heading{17}{A small program and its actual tensors}
Consider a program with a single counter $x$ initially zero. It loads the parameter $\lambda$, tests for zero, and otherwise subtracts one and repeats. Over a characteristic-zero field it halts precisely when $\lambda$ is a nonnegative integer. If $\lambda=n\in\N$ its number of configurations is $2n+3$.
\begin{center}
\begingroup
\setlength{\tabcolsep}{2pt}
\renewcommand{\arraystretch}{1.32}
\newcommand{\stepbox}[2]{\colorbox{soft}{\makebox[32pt]{\shortstack{\sffamily\footnotesize\color{sea}#1\\[3pt]$\boldsymbol{#2}$}}}}
\newcommand{\moves}{\textcolor{sea}{$\rightleftarrows$}}
{\sffamily\bfseries\small One basis vector per configuration\par}
\smallskip
\begin{tabular}{@{}ccccccccccccc@{}}
$0$ && $1$ && $2$ && $3$ && $4$ && $5$ && $6$\\
\stepbox{load}{0} & \moves & \stepbox{test}{2} & \moves &
\stepbox{sub}{2} & \moves & \stepbox{test}{1} & \textcolor{halt}{$\mid$} &
\stepbox{sub}{1} & \moves & \stepbox{test}{0} & \moves & \stepbox{halt}{0}\\[3pt]
\multicolumn{7}{c}{\sffamily\small\color{sea}Four positions retained} &&
\multicolumn{5}{c}{\sffamily\small\color{halt}Three omitted}
\end{tabular}\par
{\small The boxes give the instruction and the register value before execution.
The cut after position $3$ removes the transition to position $4$.\par}
\endgroup
\end{center}
For $n=2$ the path has length seven. It yields a solution in dimension seven and, with one padding coordinate, in dimension eight. By (15), the minimum pair catalyst has size four. Truncate after the first four configurations instead. The last forward displacement is now missing. In (11), $TS$ has diagonal $(1,1,1,0)$ while $I-P_h$ is the identity. Dropping the final coordinate on the two sides of the evaluated matrix identities repairs the output. One does not compress the unknowns before evaluating their products.

\lead{Tensor formats and entry queries}
One quadratic presentation uses 21 unknowns and 84 fixed relations before (9). Let $v$ and $q$ denote these two counts. Adding the anchor, the common slack variable, its $q$ partners and the three variables of Section 9 gives $s=v+q+5$ labels on each matrix axis before doubling. The anchor, ties, slack equation, $q$ relations and four gates give $m=3(s+q+5)$ slices. With $D=s+1$ and $H=5mD$, the undoubled marker side is
\[
       p=mH+D\binom{m+1}{2}+H\binom{m}{2}.
\]
The formats are $(m,2(p+s),2(p+s))$ and $(m,2(p+1),2(p+1))$, respectively. Here these are
\[
     (597,\ 118328210896,\ 118328210896),\qquad
     (597,\ 118328210678,\ 118328210678).
\]
For the shear $K=24$ of Section 13, order the load row first and an unmodified copy of the anchor row second. This gives
\[
                (A_n)_{111}=13848+n,\qquad (A_n)_{211}=13849.
\]
The formulas in Section 13 specify the remaining coordinates. This countdown family illustrates the construction. Its integer inputs are decidable. The next section gives a fixed universal recognizer.

\heading{18}{An explicit universal line}
Fix a register program whose input encodes a deterministic Turing machine on a two-sided blank binary tape. Number its $s\ge1$ nonhalting states from zero with initial state zero, and use the digit $0$ for halt. A transition to state $q'$ with written bit $w$ and movement $b$ ($0$ right and $1$ left) has digit $1+4q'+2b+w$. With $a_{q,j}$ the digit for state $q$ reading bit $j$, set
\[
       T=\sum_{q=0}^{s-1}\sum_{j=0}^1 a_{q,j}(4s+1)^{2q+j},
              \qquad n=2^s(2T+1).
\]
This is an effective encoding. The blank-tape binary halting problem is already universal \paperref{TM}. A finite instruction prefix can write any desired input and return the head to its starting point. For a larger alphabet, represent each symbol by a fixed-length binary block, with blank encoded by all zeros. Finite control reads and rewrites the whole block, then moves to the start of the next indicated block. Thus a general halting instance reduces to the stated convention.

\lead{The interpreter}
The register program extracts $s,T$ by repeated division by two. It stores the left and right halves as binary stacks, nearest cell first in the least significant bit, with the current cell on the right stack. It pops that bit, looks up digit $2q+j$ of the table by repeated division, and halts on zero. For a move right it pushes the written bit onto the left stack. For a move left it pushes the written bit and then the popped left bit onto the right stack. Division of natural numbers uses a countdown with a quotient and remainder. Zero and odd input headers loop. This procedure uses a fixed number of registers, irrespective of the length of the encoded tape computation.

\panel{\textbf{The resulting tensors.} One realization with 15 registers and 108 instruction positions has $v=316$ matrix variables and $q=16832$ fixed quadratic equations. The count in Section 17 gives $s=17153$ and $m=101970$, hence the fixed formats
\[
\begin{array}{lr}
 A_n & 101970\times90940592374785189286\times90940592374785189286\\
 B   & 101970\times90940592374785154982\times90940592374785154982
\end{array}
\]
The single varying coefficient is $(A_n)_{111}=373320+n$. Every other coefficient is fixed.}

\lead{Three inputs}
The code $2$ halts immediately on its simulated tape. Code $44$ moves to a second state and then halts. Code $6$ always writes zero and moves right in state zero, so it never halts on the blank tape. The two halting interpreter histories have lengths 56 and 672. Thus their least pair catalysts have sizes 28 and 336. At code 6, the no-catalyst conclusion follows from the infinite run and the proof, independent of any timeout.

\lead{The changing coefficient}
Take the first load row with sign reversed and the first core coordinate on each matrix axis. In the shear of Section 13 the unsheared entry contributes $n$, the anchor contributes $K$, and the matching singleton marker contributes $K^3$. Mixed core and marker positions vanish. With $K=72$ this gives $n+72+72^3=n+373320$.

\heading{19}{Exact conversion and asymptotic comparison}
\lead{Exactness at the boundary}
Let $\chi$ be any nonnegative finite-valued monotone on nonzero tensors that is additive on direct sums and multiplicative on grouped products. For our pairs, $\chi(B)^N\le2\chi(A)^N$ for every $N$. Taking roots gives $\chi(B)\le\chi(A)$ regardless of the computation. On integer inputs the promised rate-one comparison even uses rational maps. The new distinction is whether the factor two can ever be removed. The proof makes no assertion about computing an asymptotic rank exponent in general.

\lead{A consequence for proof systems}
Fix a computably axiomatized theory sound for statements of nonconversion on the integer family of Theorem A for a complete enumerable set. It cannot prove every true negative instance. Otherwise enumerate its proofs in parallel with the positive witnesses, using a fixed effective encoding of the assertions. This would decide membership. This is a general consequence of the reduction. This argument does not identify a particular independent input.

\lead{Conversion over fields and rings}
Theorem A fixes the format and varies one entry over fields of characteristic zero. Theorem C uses a finite-quotient problem to obtain a single family of growing binary formats that works over every nonzero commutative ring with identity.

\lead{References}
{\small
\hypertarget{rCCDJW}{\textbf{[CCDJW]}} L. Chen, E. Chitambar, R. Duan, Z. Ji and A. Winter. \href{https://arxiv.org/pdf/1003.3059}{\emph{Tensor rank and stochastic entanglement catalysis for multipartite pure states}}. Phys. Rev. Lett. 105, 200501 (2010). Theorem 10 and concluding questions.

\hypertarget{rN680}{\textbf{[N680]}} Astra research record N680. \href{https://harjassand.github.io/research/exact-catalytic-tensor-restriction/}{\emph{Fixed-format undecidability of exact catalytic tensor restriction}}. Reading edition, 24 October 2026. Research coordination by Harjas Sandhu.

\hypertarget{rBW}{\textbf{[BW]}} M. R. Bridson and H. Wilton. \href{https://arxiv.org/pdf/1401.2273}{\emph{The triviality problem for profinite completions}}. Invent. Math. 202 (2015), 839--874. Theorem 2.1.

\hypertarget{rQE}{\textbf{[QE]}} T. Sturm. \href{https://www.mpi-inf.mpg.de/fileadmin/inf/rg1/Documents/2023-07-14-lnqe.pdf}{\emph{Algorithmic Quantifier Elimination}}. Lecture notes, 14 July 2023, Section 9.2.

\hypertarget{rTM}{\textbf{[TM]}} R. Sedgewick and K. Wayne. \href{https://introcs.cs.princeton.edu/java/54computability/}{\emph{Introduction to Computer Science}}, Section 5.4, Computability. See the binary blank-tape formulation.

\hypertarget{rO}{\textbf{[O]}} OpenAI. \href{https://github.com/openai/math/tree/main/preprints/Arithmetic-tensor-geometry-December-11-2026}{\emph{Arithmetic tensor geometry}}. Preprint, 11 December 2026.

\hypertarget{rB}{\textbf{[B]}} S. Barez. \href{https://hexagonmath.org/2612.01299v1}{\emph{Tensor semistability and asymptotic slice rank over arbitrary fields}}. Hexagon 2612.01299v1 (2026).
}
\end{document}